%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.075in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Universal relations among Cassels\textendash Tate pairings of simultaneous quadratic twists},
  pdfauthor={Meng Tong},
  pdfsubject={Number theory},
  pdfkeywords={elliptic curves, quadratic twists, Cassels\textendash Tate pairing, Selmer groups}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F_2}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Bil}{\operatorname{Bil}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fr}{\operatorname{Fr}}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\leg}[2]{[#1/#2]}

\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\B}{\mathcal B}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\inv}{\operatorname{inv}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Relations among Cassels--Tate pairings]{Universal relations among Cassels--Tate pairings\\ of simultaneous quadratic twists}
\author{Meng Tong}
\date{}
\begin{document}
\begin{abstract}
We classify the linear relations over $\F$ among the first Cassels--Tate
pairings of simultaneous quadratic twists in an explicit family with
two-division field $\Q(\sqrt5)$. We fix a finite list of curves and a
compatible residue class for the positive squarefree twisting parameter.
Markings identify the two-Selmer groups modulo the Kummer images of
rational two-torsion. A relation holds for every admissible twist if
and only if it has even support and passes three squareclass tests.
In dimension two the criterion is even support and the first two tests. In each fixed even
dimension at least four, every failed relation has infinitely many
witnesses. We determine all possible ranks of each sum in every even
dimension. We also give dimension bounds under which a single twist
detects all failures simultaneously.
For lists of 42 and 76 pairwise geometrically nonisogenous curves the
sum of all the pairings is the unique nonzero universal relation.
A single twist realizes exactly this relation space in the smallest
possible dimension, respectively 10 and 14.
\end{abstract}
\maketitle

\section{Introduction}
Suppose markings identify the two-Selmer spaces of several elliptic
curves. The first Cassels--Tate pairing on each space detects which
classes lift to four-Selmer. Can a linear identity among these pairings
persist through a family of common quadratic twists? In our family
the answer can depend on a prime that is invisible in dimension two.

Zhang \cite[proof of Theorem 2.7]{Zhang} identifies Cassels pairings for
different curves with full rational two-torsion, under conditions on the
individual prime factors of the twist. Our curves have one rational point
of order two, and our congruence condition constrains the product
of the prime factors. The other two nonzero points of order two are
exchanged by Galois, so the module cannot be written as two trivial
lines over $\Q$. We keep its extension structure and use the two
dual isogenies to compare the local lifts.

For example, take
\[
 y^2=z(z^2-20z+80),\qquad
 y^2=z(z^2-45140z+5\cdot484^2).
\]
Twist both curves by a positive squarefree $D\equiv293\pmod {31240}$.
The marked pairings always agree in pure dimension two. In each
even dimension $d\ge4$ they disagree on infinitely many twists.
Section~\ref{sec:examples} explains the role of the prime 71.

\subsection{The curves}
We want the action on halves of the two-torsion points to stay
fixed while the primes of multiplicative reduction vary. To see
how the parameters achieve this, put $g=\sqrt5>0$ and $k=\Q(g)$.
Start with the conjugate pair $10\pm 2g$. Their product is
$80=5\cdot4^2$, and their difference is $4g$. Multiplying them
by conjugate squares preserves both their squareclasses over $k$
and the squareclass of their product over $\Q$. We also want the
difference to remain $4g$ times a rational square.

For a multiplier $(A+gB)^2$ the new difference is
$4g(A^2+10AB+5B^2)$. The identity
\[
 A^2+10AB+5B^2=(A+5B)^2-20B^2
\]
suggests taking $A+5B=x^2+5y^2$ and $B=xy$. This makes the
parenthesis $(x^2-5y^2)^2$. Thus the squareclasses of all three
root differences are fixed. They control the four-torsion over
$k$, and Lemma~\ref{four} will descend the identification to $\Q$.
The choice of 5 also makes the quadratic extension unramified at 2,
a fact used in the local comparison.

Take a nonempty finite list of pairs
$(x_i,y_i)$ of coprime integers with $(x_i,10)=1$ and $y_i$ even.
Omitting the index, set
\begin{align*}
 A&=x^2-5xy+5y^2,& B&=xy,& W&=x^2-5y^2,\\
 Z&=A+gB,& N&=A^2-5B^2,& s&=W^2,\\
 a&=10(A^2+2AB+5B^2),&t&=4|N|.&
\end{align*}
Our curves and their two-isogenous partners are
\begin{equation}\label{curves}
 X:\ Y^2=z(z^2-2az+5t^2),\qquad
 E:\ Y^2=z(z^2+az+5s^2).
\end{equation}
A superscript $D$ multiplies the two coefficients inside the parentheses
by $D,D^2$ in that order. Write $\cP$ for the primes dividing any $W_iN_i$,
and $M=40\prod_{p\in\cP}p$.
For odd $p$ let $\leg{b}{p}$ denote the nonsquare bit of a $p$-adic unit.
Assume that a unit class $D_*\bmod M$ has been chosen with
\begin{equation}\label{progression}
 D_*\equiv13\pmod {40},\qquad
 \leg{a_iD_*}{p}=1\ (p\mid W_i),\qquad
 \leg{(-2a_iD_*)}{p}=1\ (p\mid N_i).
\end{equation}
We impose these conditions even at primes of even valuation.
To see that the symbols are defined, recall from Section~\ref{sec:descent}
that $W_i,N_i$ are coprime and prime to $10$. Thus
$a_i^2=20W_i^4+80N_i^2$ gives $p\nmid a_i$ at every indicated prime.
An \emph{admissible twist} means a positive squarefree $D$ in this class.
The class is fixed throughout, including when we choose witnesses.

Mark $X_i^D[2]$ by the points $T,P$ with abscissae $0,D(a_i+2gs_i)$.
Section~\ref{sec:descent} identifies, under these markings, the spaces
\[
 V_D=\Sel_2(X_i^D/\Q)/\operatorname{im}(X_i^D(\Q)[2]).
\]
We take the image under the Kummer map. We use the finite-module definition of the first Cassels--Tate
pairing $L_i(D)$ for the two successive multiplications by two
\cite[Definition 3.2]{MS}. Under the principal polarization its
two arguments are classes in the same two-Selmer group. It factors
through $V_D$ and agrees with the pullback of the classical pairing
on the two-torsion of the Tate--Shafarevich group
\cite[\S6.1, pp.~40--41]{MS}. We identify $1/2$ with $1\in\F$.
The form is alternating by Cassels' theorem
\cite{Cassels} (see also \cite[Remark 1.8]{MS}). Its radical is
the projected image of $\Sel_4$ by \cite[Theorem 1.3 and Example 1.4]{MS}.
The Lean companion proves both assertions for this family.
We do not assume that the Tate--Shafarevich group is finite.

\subsection{Which relations persist?}
Let $U=\F^\ell$, where $\ell$ is the length of the list, and write
$\Phi_D(u)=\sum_i u_iL_i(D)$. Products with subscript $u$ run over
$i$ with $u_i=1$. Define
\begin{align}
 U^+&=\{u:\textstyle\sum u_i=0\},&
 J&=\{u\in U^+:\textstyle\prod_u N_i\in\Q^{\times2}\},\notag\\
 J_0&=\{u\in J:\textstyle\prod_u Z_i\in k^{\times2}\},&
 J_1&=\{u\in J_0:\textstyle\prod_u |W_i|\in\Q^{\times2}\}.\label{spaces}
\end{align}

Changing $g$ to $-g$ conjugates the middle product and preserves
its squareclass test. The two rational products are unchanged.

\begin{theorem}\label{mainthm}
For every list and class satisfying \eqref{progression}, write
$d(D)=\dim V_D$. Then
\[
 \bigcap_{d(D)=2}\ker\Phi_D=J_0,\qquad
 \bigcap_{d(D)=d}\ker\Phi_D
   =\bigcap_D\ker\Phi_D=J_1
 \quad(d\ge4\text{ even}).
\]
All intersections are over admissible twists. For each $u\notin J_0$
there are infinitely many such $D$ with $d(D)=2$ and $\Phi_D(u)\ne0$.
For each $u\notin J_1$ and each fixed even $d\ge4$ there are infinitely
many with $d(D)=d$ and $\Phi_D(u)\ne0$.
\end{theorem}

In both assertions one may require $\Phi_D(u)$ to have rank two.
Corollary~\ref{spectrum} gives all the possible ranks for a fixed $u$.

\subsection{One twist for all relations}
Theorem~\ref{mainthm} allows us to choose a different twist for
each $u\notin J_1$. Can we find a single twist on which every such
$u$ gives a nonzero form? There is a dimension obstruction to doing this
with the small twists in Theorem~\ref{mainthm}. In the example
of 42 curves below we must distinguish 41 independent directions.
In dimension four the space of alternating forms has dimension six,
so every such twist leaves some extra relations. The next theorem
gives sufficient room to distinguish all the directions at once.
Write
\[
 c_1=\ell-\dim J,\qquad c_2=\dim J-\dim J_0,\qquad c_3=\dim J_0-\dim J_1.
\]
\begin{theorem}\label{simthm}
Let $0\le r\le n$ be integers with $n-r$ even. If
\[
 \binom n2\ge c_1,\qquad nr\ge c_2,\qquad \binom r2\ge c_3,
\]
infinitely many admissible $D$ satisfy $d(D)=n+r$ and
$\ker\Phi_D=J_1$.

For each even $d\ge0$ and each linear map $C:U/J\to\Alt(\F^d)$
there are infinitely many admissible $D$ and, for each of them, an
isomorphism $f:\F^d\to V_D$ with
\[
                  f^*\Phi_D(u)=C(u+J)\qquad(u\in U).
\]
\end{theorem}

Here $\Alt(V)$ denotes the space of alternating bilinear forms.
The three inequalities are sufficient. The two-isogeny supplies an
$n$-dimensional subspace of $V_D$ with quotient of dimension $r$.
We prescribe restrictions first on the subspace, then across it and
finally on the quotient.
The last assertion realizes arbitrary maps that factor through $U/J$.
When $J=J_1$ this is the full quotient by the universal relations.
In general we do not prescribe the entire tuple of forms.

For the two explicit
lists in Section~\ref{sec:examples}, $J=J_1=\langle\one\rangle$.
In particular the 42 curves can realize any 41 independent forms in
dimension ten, followed by their sum. For a different twist the space
of relations can be much larger.

\subsection{Related work and method}
Mazur and Rubin \cite[Definition 1.2 and Theorem 3.1]{MR} compare Selmer
groups for all quadratic characters. Their Theorem 7.12 (arXiv numbering) with
$p=2$ and exponent one applies by Lemma~\ref{four}, which identifies
the four-torsion as Galois modules. Thus our curves are two-Selmer
near-companions in the sense of their Definition 7.11. This bounds
the kernels and cokernels of comparison maps to a common group
uniformly in the twist. Yu \cite[Theorem 2]{Yu} proves that such
near-companionship requires isomorphic two-torsion modules.
For our comparison we also need the local lifts to four-Selmer.
The distinct odd primes of potentially multiplicative reduction in our examples
preclude parity companionship over all characters by \cite[Corollary 7.9]{MR}.
Chiu's rigidity theorem \cite{Chiu} compares
the dimensions of the $\ell$-Selmer groups over all finite extensions
for all but finitely many primes $\ell$. Equality of those dimensions characterizes isogeny
over the base field. Our relations concern a single prime and several curves at once.

Zhang's comparison \cite[Theorem 2.7]{Zhang} concerns equality
of two pairings. We ask for all linear relations among a list of
pairings and for a single twist on which no further relations hold.
Smith \cite[Theorem 3.2]{Smith} compares the pairing of two fixed
classes across twists of an abelian variety with full rational
two-torsion under local hypotheses. Taking a product of curves turns
a sum of pairings into one pairing by additivity for the product
polarization. Here the product still has nontrivial Galois action
on two-torsion. We fix the twist when comparing the curves and
test every pair of classes in the space for that twist.

Xu \cite[Theorem 4.8]{Xu} compares two explicit block matrices.
Lei and Xu \cite[Theorem 6.3 and Remark 6.4]{LX} compute four full matrices
with arbitrarily many auxiliary primes for twists of one geometric curve.
We ask which sums vanish identically, including for curves in distinct
geometric isogeny classes.

\subsection{How the three tests enter the proof}
Section~\ref{sec:descent} identifies the marked two-Selmer groups
and gives an exact sequence $0\to K\to V_D\xrightarrow{\alpha}H\to0$.
Both ends can change with $D$. The key step is to compare local lifts
in a common four-torsion module.
An even sum cancels the global correction in the cochain formula of
Morgan and Smith \cite{MS}. We can then compute the sum locally.

The table follows a coefficient vector $u$ through three tests.
In each row we assume that $u$ lies in the space in the first column.
The last column gives the vectors for which the indicated form vanishes
\emph{for every admissible twist}. An individual twist can have a larger
kernel.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Domain & Form tested & Formula & Arithmetic data modulo two & Kernel over all $D$\\
\midrule
$U^+$ & $K\times K$ & \eqref{kk} & valuations of $N_i$ & $J$\\
$J$ & $K\times V_D$ & \eqref{kh} & $\ord_{\mathfrak p}(Z_i)$ for $\mathfrak p\mid p$, $p\in\cP$ & $J_0$\\
$J_0$ & $H\times H$ & \eqref{hh} & valuations of $W_i$ & $J_1$\\
\bottomrule
\end{tabular}
\end{center}
In the second row $\mathfrak p$ runs over the two primes of $k$
above each fixed $p\in\cP$. The split prime factors of $D$ form
a separate set $\cQ$, disjoint from $\cP$ by \eqref{progression}.
For this row the form vanishes on $K\times K$, so its second
argument factors through $H$. For the last row both arguments factor
through $H$. This explains the dimension jump in the opening example.
When $\dim V_D=2$, we have $\dim H\le1$ and every alternating form
on $H$ is zero. Dimension four first allows $\dim H=2$.

Section~\ref{sec:comparison} proves the restriction formulas. A
signed duplication formula reads the two columns of a difference
on eight-torsion. Reciprocity reduces the remaining sign terms in
each diagonal block to a form that factors through a line.
Alternation eliminates that form at the original twist.
The formulas give one inclusion in each kernel assertion.
Section~\ref{sec:realize}
proves the reverse inclusions by prescribing the three forms on their
successive domains. Split primes determine the coordinates and inert
primes adjust two isogeny pairings. Section~\ref{sec:examples} returns
to the opening example and gives the two longer lists.

\subsection{Notation used in the proof}
We suppress the dependence on $D$ in the following notation.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$x_i,y_i$ & integer parameters of the $i$th curve\\
$\cP,\cQ$ & fixed primes dividing some $W_iN_i$, and split primes dividing $D$\\
$M_2,M_4$ & common marked two- and four-torsion modules\\
$R$ & matrix of scalar local conditions indexed by $\cQ$\\
$\cA,K$ & right and left kernels of $R$, both of dimension $n$\\
$F,H$ & isogeny pairing on $\cA$ and its radical of dimension $r$\\
$V_D,\alpha$ & pure two-Selmer space and its projection onto $H$\\
$\mathsf{s},\mathbf a$ & a Selmer class in $V_D$ and its image $\alpha(\mathsf{s})$\\
$u,S_u$ & coefficient vector in $U$ and the form $\Phi_D(u)$\\
$m_p,h_p,\omega_p$ & rows detecting the three successive arithmetic conditions\\
\bottomrule
\end{tabular}
\end{center}

\input{descent}
\input{comparison}
\input{realization}
\input{examples}
\clearpage
\section*{Formal verification}
The Lean~4.36.0 source is available at
\href{https://github.com/Tom-MengTong/lean-math-papers/tree/632896c53cf11ecf016a0ea4fd16d67fb45e5456/papers/universal-cassels-relations}{\texttt{github.com/Tom-MengTong/lean-math-papers}}
(commit \texttt{632896c53c}, directory \texttt{papers/universal-cassels-relations}).
The two projects start from the integer data and \eqref{progression} and use
\href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{mathlib}
and \href{https://github.com/TauCetiProject/TauCeti/tree/d91980bdc255e6e50506be147ad9bcb88eb9fcc0}{Tau Ceti}.
See \href{https://github.com/Tom-MengTong/lean-math-papers/blob/632896c53cf11ecf016a0ea4fd16d67fb45e5456/papers/universal-cassels-relations/VERIFICATION.md}{\texttt{VERIFICATION.md}} for build instructions.
Names below are in \texttt{CasselsRelations.Arith}. The PARI/GP calculation
in Section~5.1 is a separate numerical check.

For each $i$, \texttt{Statement.cochain} expresses $L_i(D)$ as a sum
of local invariants on the two-torsion of the Tate--Shafarevich group
of $X_i^D$. The result holds for every admissible choice of lifts and
correction cochains. The theorem \texttt{Statement.alternating} proves
alternation for every sum. For each $L_i(D)$, \texttt{Outcome.radical}
identifies its radical with the image of the four-Selmer group in $V_D$. The comparison with a separate
classical definition of the pairing on the Tate--Shafarevich group
uses \cite[\S6.1]{MS} and lies outside the formalization.

The following entries give the principal results. The three tests
in \texttt{Conclusion} apply directly to sums of the local invariants.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{mainthm}, squareclass tests &
\texttt{Conclusion.universal}, \texttt{Conclusion.planes},\\
& \texttt{Conclusion.fixed\_dimension}\\
Theorem~\ref{mainthm}, intersections &
\texttt{Statement.intersections}, \texttt{Statement.every}\\
Theorem~\ref{simthm} &
\texttt{Statement.simultaneous}, \texttt{Statement.all\_forms}\\
Proposition~\ref{blocks} &
\texttt{Domain.left}, \texttt{Domain.mixed}, \texttt{Domain.quotient}\\
Proposition~\ref{prescribe} & \texttt{Statement.prescribe}\\
Corollary~\ref{spectrum} & \texttt{Ranks.classification}\\
Section~\ref{sec:examples}, minimal dimensions &
\texttt{Illustration.minimum42}, \texttt{Illustration.minimum76}\\
\bottomrule
\end{tabular}
\end{center}

\section*{AI assistance}
AI systems were used extensively to develop the arguments, draft and
revise the manuscript, write the Lean proofs and verification programs,
and review the proofs.

\input{references}
\end{document}

%% file: descent.tex
\section{The common Selmer space}\label{sec:descent}
To add pairings on different curves we need a common domain.
The marked two-torsion already identifies the ambient cohomology
groups. Identifying the Selmer subgroups requires more. At a prime
dividing the twist, the Kummer map sees the Galois action on halves
of two-torsion points. We first show that this action is common,
then compare the local images at every place. Finally we project
onto a one-dimensional quotient of the two-torsion module. The
resulting scalar Selmer groups give the two ends of \eqref{exact}.

 Write $e$ for the additive Weil
pairing on the marked plane $M_2=\langle T,P\rangle$. All vector spaces
and matrix entries below are over $\F$ unless specified otherwise.

\subsection{Arithmetic of the parameters}
Expansion gives
\begin{equation}\label{gamma}
 s=A^2+10AB+5B^2,\quad a^2-20s^2=5t^2,\quad
 \gamma=a+2gs=(10+2g)Z^2 .
\end{equation}
We have $(A,B)=1$, $(A,10)=1$ and $N\equiv1\bmod4$.
Indeed a prime dividing $xy$ cannot divide $x^2+5y^2$ under our
primitivity conditions. Both $W$ and $N$ are units at 2 and 5.
Their prime divisors split in $k$ by the two norm identities, so exceed 5.
They are coprime. At a common divisor, $z=x/y$ would satisfy $z^2=5$,
and $(z^2-5z+5)^2-5z^2$ reduces to $200-100z$, which would force $z=2$.

The quotient of $E$ by $(0,0)$ is $X$ by the two-isogeny formula.
The roots on $X$ are $0,\gamma,\bar\gamma$, and on $E$ the two nonzero
roots are $(-a\pm gt)/2$. In both cases the rational two-torsion is
generated by $(0,0)$ and the two-division field is $k$. The
abscissa map on a model $Y^2=z(z^2+c z+b)$ sends $(0,0)$ to the
class of $b$ and the identity to 1. It gives the Kummer projection for
the isogeny into the curve. This follows by taking the function $z$
with divisor $2(0,0)-2(O)$, or by the two-isogeny descent in
\cite[Chapter X, \S4]{Sil}. At a split root $r$ the corresponding
function is $z-r$, evaluated at the root by the product of the other
two differences. Thus on either side the torsion projection is 5,
and no rational point doubles to the nonzero rational two-torsion.

\begin{lemma}\label{four}
The markings extend to a common Galois module on the four-torsion of
the targets. The Kummer class of $T$ in $H^1(\Q,M_2)$ is common.
\end{lemma}
\begin{proof}
Over $k$ the actions on halves of $T,P$ are determined by their
two-Kummer cocycles. Pairing with $T,P$ gives respectively the
squareclasses of the abscissa and its difference from $\gamma$.
For $T$ the values are $5t^2,-\gamma$, and for $P$ they are
$\gamma,\gamma(\gamma-\bar\gamma)=4gs\gamma$. They are independent
of the index by \eqref{gamma} and $s=W^2$. Since the plane is trivial
over $k$, the cocycles agree there.

Choose lifts of the marked bases. For two actions modulo four the
ratio minus the identity, divided by two, is a cocycle with values in
$\operatorname{End}(M_2)$ under conjugation. It factors through
$\Gal(k/\Q)$ by the preceding agreement. Write $\sigma$ for its nonidentity element.
The points $P$ and $P+T$ form a basis exchanged by $\sigma$.
Conjugation therefore exchanges the two diagonal matrix units and
also exchanges the two off-diagonal units. On each such pair the
kernel of $1+\sigma$ and the image of $\sigma-1$ are both the line
spanned by the sum of the pair. A cocycle is determined by its value
at $\sigma$ in this kernel, and values in the image give coboundaries.
Thus the difference cocycle is a coboundary. Changing the lifts by
$1+2C$, where $C$ represents that coboundary, aligns the two actions
modulo four. Twisting multiplies every action by
the same sign. The common action on halves also identifies the Kummer
classes of $T$.
\end{proof}

\subsection{Local images}
We use the Kummer images of $X_i^D$ in $H^1(\Q_v,M_2)$ and their
projections by $e(T,-)$ to squareclasses. The scalar condition on each side means the image of the local
abscissa map, or equivalently the projection of the ordinary Kummer
image to the quotient line. The two scalar local conditions
from $X_i^D$ and $E_i^D$ are orthogonal complements for the Hilbert
symbol by local isogeny duality. In \cite[Proposition 6.1]{MS}
the conditions are products of local subgroups, so testing classes
supported at one place gives the asserted local orthogonality.
At a finite prime the size of the ordinary local image is the order of
the local two-torsion times $|2|_v^{-1}$, by the index of multiplication
by two on an open formal subgroup.

At good odd primes off $D$ the image is unramified. Indeed division by
two lifts over the maximal unramified extension by good reduction and
the size agrees with the order of the Frobenius coinvariants. For
$p\in\cP$ a target with bad reduction has unit $c_4$ and discriminant
$1280s^2(5t^2)^2D^6$, of valuation $4b$ where $b=\ord_p(WN)$.
The reductions at $W$ and $N$ have nodes at $aD$ and $0$ respectively.
Their tangent squareclasses are $aD$ and $-2aD$, so the reduction is
nonsplit multiplicative by \eqref{progression}. On the Tate curve over
the unramified quadratic extension the component group is $\Z/(4b)$,
by Tate uniformization \cite[Chapter V]{Adv}. The nonsplit twist
composes Frobenius with inversion, hence acts by negation on components.
Rational components are $0,2b$. Both admit halves over the maximal
unramified extension, as do all units there. Thus here too the image
is unramified and fills the unramified plane by size. Its projection
is the unit line, as is the dual condition.

At a prime $q\mid D$ the untwisted curve has good reduction. A local
two-torsion point with label $w\in M_2^{\Fr_q}$ has Kummer value $w$
on a tame generator, since twisting acts by negation on its halves.
These classes exhaust the local image by size. Lemma~\ref{four} gives
the same image on all targets. At inert $q$ the scalar condition on
both sides is the unit line supplied by the torsion point. At split
$q$ the target condition is generated by $D(10+2g)$ and the source
condition by $-D(10+2g)$. For the latter use
\[
 -(-a+gt)/2=(\gamma-gt)^2/(4\gamma).
\]

At infinity the nonzero roots of the target are positive. The point $T$
lies on the nonidentity component and generates the local image, with
trivial projection. At 5 the local image has order two, with generator
the class of $T$ and projection 5. At 2 we have $s\equiv1$ and
$a/2\equiv5\bmod8$. At $z=12$ the target cubic divided by 64 is
\[
 3(9-3(a/2)D+5N^2D^2)\equiv1\pmod8.
\]
The two projections 3 and 5 already give the full image of size four,
so the projection is injective and the opposite scalar condition is
$\langle5\rangle$. To compare the lifts of 3 put $\theta=(1+g)/2$.
Then $\gamma/4=(a/2-s)/2+s\theta\equiv2+\theta\bmod4$.
The readings $3-D\gamma/4$ are units with a common residue modulo four.
To see what the ratio measures, subtract the two Kummer classes
above 3. Since their projections agree, exactness expresses the
difference as the image of a character $\chi$ with values in
$\langle T\rangle$. Over $k_2=\Q_2(g)$, pairing with $P$ reads
$\chi$ because $e(T,P)=1$. The function $z-D\gamma$ at $z=12$
gives precisely the ratio of the two displayed units modulo squares.

Write that ratio as $1+4u$. Adjoining its square root amounts to
solving $v^2+v=u$ with $\sqrt{1+4u}=1+2v$. The reduced polynomial
is separable, so this extension is at most unramified. The fields
$k_2$ and $\Q_2$ have the same inertia group, whence $\chi$ itself
is unramified. The only nonzero unramified quadratic character of
$\Q_2$ cuts out $k_2$. Multiplied by $T$ it is the coboundary
$\sigma\mapsto\sigma P-P$ in $M_2$. Thus the difference is zero
already over $\Q_2$.
This completes the identification of all local images and of $V_D$.

\subsection{The two scalar spaces}
Write $\cQ$ for the split prime factors of $D$ and use column coordinates
indexed by $\cQ$. Put
\begin{align*}
 \eps_q&=\leg{-1}{q},& R_{qj}&=\leg{j}{q}\quad(j\ne q),&
 R_{qq}&=\leg{((D/q)(10+2g))}{q},\\
 G(v)&=\diag(v)+vv^t,&
 \cA&=\ker R,& K&=\ker R^t .
\end{align*}
In the diagonal, $D/q$ is an integer and either root of 5 works since
the norm of $10+2g$ is 80. Reciprocity gives $R+R^t=G(\eps)$.

Let $\pi(w)=\prod_{q\in\cQ}q^{w_q}$ in this paragraph only.
The scalar Selmer groups projected from the target and source local
conditions, modulo the incoming class 5, have representatives
\[
             \pi(w)\quad(w\in\cA),\qquad
             (-1)^{\eps^tb}\pi(b)\quad(b\in K).
\]
Indeed the valuations off 5 can occur only on $\cQ$. The sign on
the target is positive and the source representative must be $1\bmod4$.
At 5 every split prime and $-1$ are squares. Dividing at $q$ by the
allowed ramified generator to the power $w_q$ gives $Rw=0$ on the
target. The sign and change of generator add
$\eps\eps^t+\diag(\eps)$ on the source, giving the transpose.

\begin{lemma}\label{sequence}
There is a common alternating isogeny pairing $F$ on $\cA$ and an
exact sequence
\begin{equation}\label{exact}
  0\longrightarrow K\longrightarrow V_D
     \xrightarrow{\alpha}H=\rad F\longrightarrow0 .
\end{equation}
The opposite isogeny pairing $F'_i$ on $K$ equals $L_i(D)|_K$.
In particular $n=\dim K=\dim\cA$, $r=\dim H$ give $d=n+r$ with $n-r$ even.
\end{lemma}
\begin{proof}
Apply the Selmer exact sequence to
$0\to\langle T\rangle\to M_2\to\F\to0$ on a target with the local
conditions just computed. The connecting image on global invariants
is the class 5. The kernel of the scalar obstruction pairing on
the quotient Selmer group is the image of ordinary two-Selmer by
\cite[Theorem 1.3 and \S6.1]{MS}. This pairing is the restriction of
the classical alternating pairing on the isogenous source for the
two dual isogenies with composite $[2]$. The torsion projection 5
lies in its radical. Removing the common torsion class therefore
gives \eqref{exact}.

To specify the directions, write $X=X_i^D$, $E=E_i^D$ and
$X\xrightarrow{\lambda}E\xrightarrow{\phi}X$, with
$X[\lambda]=\langle T\rangle$ and $\phi=\widehat\lambda$.
The local points of $X$ give the conditions for $\Sel_\phi(E)$,
hence $F$ on $\cA$ is on the $E$ side. The sequence with its local
conditions is common, so $F$ is common by naturality.
Reversing the arrows gives $F'_i$ on the quotient of $\Sel_\lambda(X)$
identified with $K$.

For the restriction assertion, pull the multiplication-by-two sequence
for $X[4]$ back along $X[\lambda]\hookrightarrow X[2]$.
The middle term becomes $X[\lambda\circ[2]]$.
Applying $\lambda$ maps this term to $E[2]$, maps the kernel
$X[2]$ onto $E[\phi]$ and induces the identity on the quotient
$X[\lambda]$. These maps respect local conditions by Kummer
functoriality. The dual of the kernel map is the same inclusion
$X[\lambda]\hookrightarrow X[2]$ under the Weil pairings.
Applying \cite[Theorem 1.3(ii)]{MS} to both maps of sequences gives
$F'_i=L_i(D)|_K$. The same argument with $E,X$ exchanged applies
to $F$. Alternation gives the parity assertion.
\end{proof}

%% file: comparison.tex
\section{Comparing the pairings}\label{sec:comparison}
The common domain from Section~\ref{sec:descent} lets us ask
whether a proposed relation holds on a given twist. We first
translate the squareclass tests of \eqref{spaces} into parity sums
at individual primes. Proposition~\ref{blocks} shows where these
same sums enter the pairing. Its proof occupies the rest of the
section. We compute the local differences of lifts, identify the
characters of the two columns on eight-torsion, and use alternation
to remove signs at the fixed twist.

Write $S_u=\Phi_D(u)$. For each $p\in\cP$ set
\[
 m_p(u)=\sum_i u_i\ord_p N_i,\quad
 \omega_p(u)=\sum_i u_i\ord_p W_i,\quad
 (v_p)_q=\leg{q}{p},\quad \bar v_p=v_p+\leg{-1}{p}\eps .
\]
The sums are taken modulo two. We use arithmetic Frobenius
for the unramified readings below. Among the terms in $m_p$ separate the
two possible values of $A_i/B_i\bmod p$, which square to 5. For $u\in J$
the two partial sums agree. Call their common value $h_p(u)$ and put
$\mathbf d(u)=\sum_p h_p(u)\bar v_p$. Quadratic reciprocity gives $(\bar v_p)_q=\leg{p}{q}$.

\begin{lemma}\label{rows}
The common kernels of the rows $m_p$ on $U^+$, $h_p$ on $J$ and
$\omega_p$ on $J_0$ are respectively $J,J_0,J_1$.
\end{lemma}
\begin{proof}
The first assertion follows from $N_i\equiv1\bmod4$, which excludes the
negative of an odd square. The last
follows from unique factorization in $\Z$. For the middle assertion
each $N_i$-prime divides $Z_i$ at exactly one prime of $k$, the one
with $g\equiv-A_i/B_i$. The valuation is $\ord_p N_i$ there.
For $u\in J$, $\mathfrak z=\prod_u Z_i$ has norm $r_0^2$ with $r_0>0$.
The form $x^2-(5-g)xy+5y^2$ is positive definite at $g>0$.
Thus the product $\mathfrak z$ is positive at this embedding and,
since its norm is positive, also at the conjugate embedding. The positive rational number
\begin{equation}\label{trace}
 c_0=\tr_{k/\Q}(\mathfrak z)+2r_0=(\mathfrak z+r_0)^2/\mathfrak z
\end{equation}
represents $\mathfrak z$ modulo squares in $k$. At every rational prime other
than 5 its valuation parity equals that of $\mathfrak z$ at a prime above it,
since only 5 ramifies. Thus $c_0$ is $\prod_p p^{h_p(u)}$ up to 5
and rational squares. This proves sufficiency, and necessity follows
by taking valuations in $k$.
\end{proof}

\begin{prop}\label{blocks}
The successive restrictions of $S_u$ along \eqref{exact} are as follows,
where $b,b'\in K$, $\mathsf{s},\mathsf{s}'\in V_D$, $\mathbf a=\alpha(\mathsf{s})$ and $\mathbf a'=\alpha(\mathsf{s}')$.
\begin{align}
 S_u(b,b')&= b^t\Big(\sum_p m_p(u) G(\bar v_p)\Big)b'
                      &&(u\in U^+),\label{kk}\\
 S_u(b,\mathsf{s})&= b^t\Big(\diag(\mathbf d(u))+\sum_p h_p(u)\bar v_p v_p^t\Big)\mathbf a
                      &&(u\in J),\label{kh}\\
 S_u(\mathsf{s},\mathsf{s}')&= \mathbf a^t\Big(\sum_p\omega_p(u)G(v_p)\Big)\mathbf a'
                      &&(u\in J_0).\label{hh}
\end{align}
\end{prop}

\subsection{Cancellation of the global term}
We detail the local comparison used in the proof. Lift the bases of
Lemma~\ref{four} to two-adic Tate bases. Write $\rho_i$ for the
untwisted actions, $\bar\rho_\sigma$ for their common reduction modulo two
and, for $u\in U^+$, set
\[
 \B_u(\sigma)=\sum_i u_i(\rho_i(\sigma)-\rho_1(\sigma))/4\bmod2 .
\]
This expression is unchanged by a common quadratic twist. We choose the halves of
$T$ and $P$ as in Lemmas~\ref{character} and~\ref{upper} below
before forming these differences.

Fix the twist and suppress it from the notation. By Lemma~\ref{four}
the exact sequence of Galois modules
\[
  0\longrightarrow M_2\xrightarrow{\iota} M_4
       \xrightarrow{[2]}M_2\longrightarrow0
\]
is common to all the curves. The two copies of $M_2$ are identified
by the markings, which preserve $e$ since all invertible maps of a
binary plane preserve its nonzero alternating form. The local Kummer
conditions on $M_4$ may still vary with the curve.

For $\mathsf{s},\mathsf{s}'\in V_D$ choose representatives in ordinary two-Selmer, and
then common global cocycles $\xi,\zeta$ in $M_2$. Choose a single
continuous cochain $f$ in $M_4$ lifting $\xi$, for example by a
set-theoretic section. Its differential takes values in $\iota M_2$.
Following \cite[Definition 3.2, pp.~11--12]{MS}, choose a global
two-cochain $\kappa$ with values in $\overline{\Q}^{\times}$ satisfying
\[
                   d\kappa=\iota^{-1}(df)\cup_e\zeta .
\]
The right hand side uses only the common sequence and the two chosen
cocycles, so the same $\kappa$ works for every curve.

Put $G_k=\Gal(\overline{\Q}/k)$. In this family we may take $f$ to be a cocycle and
$\kappa=0$. Indeed $P,P+T$ form a basis permuted by Galois, so
$M_2\simeq\operatorname{Ind}_{G_k}^{G_{\Q}}\mu_2$. Shapiro's lemma and
Kummer theory identify $H^2(\Q,M_2)$ with $\operatorname{Br}(k)[2]$,
compatibly with localization. The obstruction to lifting $[\xi]$
vanishes at every place by the local Kummer conditions, hence globally
by the Brauer local-global theorem. Lifting a coboundary then gives a
lift of $\xi$ itself. Such a global lift need not be locally Kummer
at level four. We keep the general correction to make its cancellation explicit.

At each place $v$ let $g_{iv}$ be a local four-Kummer cocycle
projecting to $\xi_v$. We can arrange equality of cocycles by lifting
the required coboundary. In additive notation the local cocycle in
the pairing formula for curve $i$ is
\[
       \iota^{-1}(f_v-g_{iv})\cup_e\zeta_v-\kappa_v .
\]
Partition the selected indices into pairs. For each pair $i,j$ subtract
these expressions before applying the local invariant. The correction
$\kappa_v$ cancels exactly, leaving
$\iota^{-1}(g_{jv}-g_{iv})\cup_e\zeta_v$. The difference of the two
global pairing values equals their sum since both are killed by two.
The difference of local lifts takes values in $\iota M_2$, where signs
also agree. Identifying this submodule with $M_2$ and adding over
the pairs gives the following local contribution to $S_u$.
\begin{equation}\label{cup}
 \inv_v\left(\Big(\sum_i u_i(g_{iv}-f_v)\Big)\cup_e\zeta_v\right).
\end{equation}
Here the invariant is in bits. One may replace $f_v$ by any common
local cochain lift. The change is a cochain in $M_2$ repeated
an even number of times. For the same reason the differential of
the sum is zero, since each $g_{iv}$ is a cocycle. For two choices of $g_{iv}$ lifting the same cocycle, their
difference in $M_2$ maps into the local four-Kummer image.
Its class lies in the two-Kummer image by exactness of the local
conditions \cite[\S6.1]{MS}. This image is self-orthogonal under
local duality, so the difference pairs trivially with $\zeta_v$.
A change of representative of
$\xi_v$ can be lifted by a common coboundary. Thus \eqref{cup}
is bilinear on local classes. Good odd primes away from $D$ contribute
zero by unramifiedness.

At $q\mid D$ let $w,w'$ be the tame values of the two classes,
in $M_2^{\Fr_q}$. By Section~\ref{sec:descent} we can take the
point with two-torsion label $w$. Choose $S_i$ with $4S_i=w$
using a common coordinate lift $\tilde w$ modulo eight.
The cocycle $\sigma S_i-S_i$ lies in the four-torsion, whose
coordinates in the eight-torsion are even. Thus it has
coordinates $(\chi_D(\sigma)\rho_i(\sigma)-1)\tilde w/2$ modulo four,
where $\chi_D$ is the twisting sign. Subtracting the reference cocycle
and summing gives the unramified cocycle $\B_u(\sigma)w$.
Pairing an unramified class with a tame one gives the contribution
\begin{equation}\label{moving}
                         e(\B_u(\Fr_q)w,w').
\end{equation}
Indeed evaluation of the cup product on Frobenius and a tame generator
pairs the Frobenius value with the invariant inertia value.

At $p\in\cP$ both inputs are unramified, with Frobenius values $w,w'$.
In a bad curve put $\nu_i=\ord_p(W_iN_i)$ and let $v$ be the smooth
two-torsion direction. It is $T$ at $W_i$, and $P$ or $P+T$ at $N_i$
according to which nonzero root avoids the node. These last choices
distinguish the two values of $A_i/B_i$ by \eqref{gamma}.
Here $M_4$ is unramified. Indeed the Tate parameter has valuation
$4\nu_i$ and its unit part has a fourth root over the maximal
unramified extension. The nonsplit twist is unramified, and good
reduction also gives unramified four-torsion. With $\xi_v$ unramified,
lift its Frobenius value to $M_4$ and extend to an unramified cocycle
(the unramified quotient is procyclic and $M_4$ is finite).
With this common choice of $f_v$ in \eqref{cup}, each difference
$g_{iv}-f_v$ is itself a cocycle, so we may compute term by term.

On the Tate curve
let $j$ be the component of a half of the local point, chosen over
the maximal unramified extension. Then
\[
 -2j=2\nu_i e(w,v)\pmod {4\nu_i}.
\]
Indeed Frobenius negates components and the nonsmooth two-torsion
points have component $2\nu_i$. A further half takes a square root of
a Tate representative of valuation $j$, with inertia bit $j\bmod2$
along $v$. Units have square roots over the maximal unramified extension.
As $j\equiv \nu_i e(w,v)\bmod2$, this curve contributes
\begin{equation}\label{old}
                   \nu_i e(w,v)e(v,w')
\end{equation}
before summing with the coefficients $u_i$. Good curves give zero here.

\subsection{Reading the two columns on eight-torsion}
We give a direct calculation at a fixed twist. Two features matter.
We need the signs of the products of the $W_i$ and $N_i$, and a
Galois element can negate a chosen half of a two-torsion point.
The latter sign will be common to the curves and cancel in an even sum.

The residual matrix is upper unipotent with upper entry the additive
character of 5. Multiplication and the cyclotomic determinant give
\[
 \B_u(\sigma\tau)=\B_u(\sigma)\bar\rho_\tau+\bar\rho_\sigma\B_u(\tau),
 \qquad \tr(\bar\rho_\sigma^{-1}\B_u(\sigma))=0.
\]
Indeed for $A'_i=(\rho_i(\sigma)-\rho_1(\sigma))/4$ the determinant
of $1+4\rho_1(\sigma)^{-1}A'_i$ is 1. Expanding modulo eight gives
the trace identity after summation. In particular the lower left
entry $\eta=(\B_u)_{21}$ is a quadratic character by the product rule.

We describe a signed version of the two-descent calculation.
For $Y^2=f(z)$ with $f$ a monic separable cubic and $f(e)=0$, put
\[
       b_e(R)=\frac{(z(R)-e)^2-f'(e)}{2Y(R)} .
\]
We use this function at points of order eight. Duplication gives
$b_e(R)^2=z(2R)-e$, and $b_e(-R)=-b_e(R)$. Translation by a point
$V$ of order two multiplies $b_e$ by $(-1)^{e_2(V,(e,0))}$, writing
$e_2$ in bits. Indeed translation by $(a',0)$ sends
$(z,Y)$ to
\[
 \left(a'+\frac{f'(a')}{z-a'},-\frac{f'(a')Y}{(z-a')^2}\right).
\]
Substitution gives sign $+1$ for $a'=e$ and $-1$ for the other two roots.

Suppose the same basis vector modulo four represents $Q_i$ in each
curve and $\sigma Q_i=sQ_i$ with a common $s\in\{1,-1\}$.
Choose corresponding lifts $2R_i=Q_i$ modulo eight.
Then $V_i=\sigma R_i-sR_i$ lies in the two-torsion. The corresponding
column of $\B_u(\sigma)$ is $\sum_i u_iV_i$ in the markings, since
the reference term occurs an even number of times. Suppose also that
$\sigma$ fixes the roots $e_i$ corresponding to one marked point.
The sign on $\prod_u b_{e_i}(R_i)$ reads the pairing of this column
with that point. Indeed the common factor $s$ occurs an even number
of times. The element whose square root is being tested is
$\prod_u(z(Q_i)-e_i)$.

\begin{lemma}\label{character}
Let $\chi_b$ denote the additive
quadratic character of $b$. For $u\in U^+$ we have
$\eta|_{G_k}=\chi_{\prod_u N_i}$. For $u\in J$ we have
\[
 \B_u=\begin{pmatrix}\delta&\mu\\0&\delta\end{pmatrix},
 \qquad \delta|_{G_k}=\chi_{\mathfrak z},\qquad
 \delta(\Fr_q)=\mathbf d(u)_q\quad(q\in\cQ),
\]
where $\mathfrak z=\prod_u Z_i$ and $\delta$ is a quadratic character
over $\Q$.
\end{lemma}
\begin{proof}
We first align explicit halves of $T$ on the untwisted curves. Choose
$c^2=-20+8g$ once. Put $h=4gN$ and $Q=(h,hc(x+gy)^2)$ in each curve.
The identities
\[
 h^2=5t^2,\quad 2(h-a)=c^2(x+gy)^4,\quad
 h-\gamma=(2g-10)Z(x+gy)^2
\]
give $2Q=T$ by duplication. For $\sigma\in G_k$, $\sigma Q-Q$ is
the same multiple of $T$ in every curve. If $\sigma g=-g$, adding
$P$ to $Q$ gives abscissa $-h$ and ordinate ratio
\[
 -\frac{\gamma(\gamma-\bar\gamma)}{(h-\gamma)^2}
 =-\frac{4g(10+2g)}{(2g-10)^2}\frac{(x-gy)^2}{(x+gy)^2}.
\]
The ratio for $\sigma Q$ is $-(\sigma c/c)(x-gy)^2/(x+gy)^2$.
Thus the choice between $P$ and $P+T$ is common as well. In the
common four-torsion, the halves differ by invariant two-torsion.
Negating individual halves aligns them without changing their abscissae.
We may take these as the common first vector modulo four.
Indeed this takes one common basis change congruent to the identity
modulo two. Conjugating by it leaves the divided differences modulo
two unchanged. Choose the Tate bases with that first vector before
computing any Frobenius readings.

For $\sigma\in G_k$ these halves are fixed up to a common sign.
The signed calculation for $e_i=0$ reads the lower entry from
$\prod_u h_i$, of class $\prod_u N_i$. For $e_i=\gamma_i$ it
reads the upper entry from $\prod_u(h_i-\gamma_i)$, of class
$\mathfrak z$. Thus the two entries of the first column on $G_k$
are $\chi_{\mathfrak z}$ and $\chi_{\prod_u N_i}$.

Now suppose $u\in J$. It remains to show that $\eta$ vanishes on the
other coset. Take $\tau g=-g$. The product rule gives
$(\B_u)_{11}(\tau^2)=\eta(\tau)$. If $w^2=\mathfrak z$, then
$(w\tau(w))^2=\prod_u N_i$ is a rational square. Hence $w\tau(w)$
is rational and $\tau^2(w)=w$. This proves $\eta(\tau)=0$.
The trace identity now makes the diagonal entries equal, and the
product rule makes their common value $\delta$ a character.
Evaluating \eqref{trace} at a split $q$ gives $\delta(\Fr_q)=\mathbf d(u)_q$.
\end{proof}

\begin{lemma}\label{upper}
The second basis vector modulo four may be chosen so that, for
$u\in J$,
\[
              (\mu+\delta)|_{G_k}=\chi_{\prod_u W_i}.
\]
The product on the right retains its sign.
\end{lemma}
\begin{proof}
Work on the untwisted curves as before. Fix $\theta$ with
$\theta^2=4g(10+2g)$. For the half $Q'_i$ of $P_i$ given by the
second basis vector we can arrange
\[
                      z(Q'_i)-\gamma_i=\theta Z_i W_i .
\]
Indeed the square of the left side is
$\gamma_i(\gamma_i-\bar\gamma_i)$ by translation by $P_i$.
Adding $T_i$ switches the sign, since the new abscissa is
$\gamma_i\bar\gamma_i/z(Q'_i)$. This individual basis change
$1+2E_{12}$ commutes modulo four with every action, since
$E_{12}$ commutes with the residual action. It fixes the first
basis vector. Make all these choices before lifting the bases
to the Tate modules.

If $\sigma\in G_k$ fixes $\theta$, each $Q'_i$ goes to itself up to
sign, and the sign is common by the four-torsion identification.
Using $e_i=\gamma_i$ in the signed calculation gives
$\mu(\sigma)=\chi_{\prod_u Z_i W_i}(\sigma)$. This proves the
formula on $G_{k(\theta)}$.

On $G_k$ the entries of $\B_u$ are additive. For $\sigma\in G_k$
and any $\tau$ the product rule gives
$\B_u(\tau\sigma\tau^{-1})=\bar\rho_\tau\B_u(\sigma)\bar\rho_\tau^{-1}
=\B_u(\sigma)$ by Lemma~\ref{character}. Both sides of the proposed
formula are therefore invariant under conjugation. Take $\tau g=-g$.
The stabilizers of $\theta$ and $\tau(\theta)$ in $G_k$ generate $G_k$.
Indeed they have index at most two and, if both are proper and equal,
$\theta\tau(\theta)$ belongs to $k$, although its square is $-80^2$.
This is impossible in a real field. The formula follows.
\end{proof}

\subsection{The three restrictions}
\begin{proof}[Proof of Proposition~\ref{blocks}]
On $K$ the tame values at split primes are $b_q T$, and at inert
factors of $D$ they vanish. At $p\in\cP$ the Frobenius value is
$(\bar v_p^tb)T$ by the signed representative. Thus \eqref{moving}
gives a diagonal with entries $\eta(\Fr_q)$, and \eqref{old} gives
the outer products of $\bar v_p$ with coefficients $m_p(u)$.
The inputs vanish locally at 2 and 5. In particular at 2 the
signed scalar representative can be 5 modulo squares, but 5 is
the boundary of the nonzero quotient point and maps to zero in
$H^1(\Q_2,M_2)$. At infinity the sign contributes a fixed multiple
of $\eps\eps^t$ since $D>0$ leaves the real twist trivial.
By Lemma~\ref{character} and quadratic reciprocity, the column with
entries $\eta(\Fr_q)$ equals $\sum_p m_p(u)\bar v_p$ up to a
multiple of $\eps$ from the sign of $\prod_u N_i$. On $K$ we have
$\diag(\eps)=\eps\eps^t$ as bilinear forms, since
$G(\eps)=R+R^t$ vanishes there. The difference between the two sides
of \eqref{kk} is thus a multiple of
$(\eps^tb)(\eps^tb')$. This difference is alternating, and an
alternating form factoring through a line is zero. This proves \eqref{kk}.

Suppose $u\in J$. Choose representatives of $V_D$ by adding the
torsion class as needed to put the primary dyadic class in $\{1,3\}$.
This linear normalization complements the class 5 and preserves the
kernel representatives. Denote the tame values at $q\in\cQ$ and the
unramified values at $p\in\cP$ by
\[
 c_q(\mathsf{s})T+\alpha_q(\mathsf{s})P,\qquad z_p(\mathsf{s})T+(v_p^t\mathbf a)P
\]
respectively. The functions $c_q,z_p$ are linear. Write
$f\wedge j=f\otimes j+j\otimes f$. At split moving primes
\eqref{moving} contributes $\mathbf d(u)_q(c_q\wedge\alpha_q)$ and the
diagonal $\mu(\Fr_q)\alpha_q(\mathsf{s})\alpha_q(\mathsf{s}')$.
Interchanging the split roots replaces $c_q$ by $c_q+\alpha_q$
and preserves the wedge. At inert factors
the two labels lie on the line of $T$, giving zero.
At $p\in\cP$ the transvections $\nu_i e(-,v)v$ in \eqref{old} sum to
\[
              \begin{pmatrix}h_p&\omega_p+h_p\\0&h_p\end{pmatrix}.
\]
They give $h_p(z_p\wedge(v_p^t\alpha))$ and the outer product
$(\omega_p+h_p)v_pv_p^t$.

At infinity and 5 a nonzero first input is represented by $T$.
Dividing by four as in \eqref{moving} gives the cocycle $\delta T$.
At infinity the second primary is positive. At 5, \eqref{trace}
shows that $\delta$ is locally represented by 1 or 5, since it differs
from the rational character of $c_0$ by at most the character of 5,
and the split primes are squares at 5. The cocycle for $5$ times $T$
is the coboundary of $P$. Both places thus give zero.

At 2 the local projection is injective by Section~\ref{sec:descent}.
Before normalization the projected squareclass is represented by
$\prod q^{\alpha_q(\mathsf{s})}$ up to the factor 5. Multiplication by 5 changes neither
its residue modulo four nor any of its split-prime valuations.
Among $1,3$ there is exactly one representative with that residue.
It is 3 precisely when $\sum_q\eps_q \alpha_q(\mathsf{s})=1$. Thus the normalized
local class is $\eps^t\mathbf a$ times the unique local class above 3.
The contribution of \eqref{cup} at 2 is consequently
\[
                  \tau_u(\eps^t\mathbf a)(\eps^t\mathbf a')
\]
by bilinearity, for some $\tau_u\in\F$. Its value will not be needed.

For $u\in J$, Lemmas~\ref{character} and~\ref{upper} give
\[
 (\mu(\Fr_q))_{q\in\cQ}
   =\sum_p(h_p+\omega_p)\bar v_p+c\eps
   =\sum_p(h_p+\omega_p)v_p+c'\eps
\]
for bits $c,c'$. Here $\bar v_p$ reads $p$ at the split primes,
and passing to $v_p$ absorbs the reciprocity signs into $c'$.
On $H\subseteq\cA$ we again have $\diag(\eps)=\eps\eps^t$.
The wedge terms are alternating. Consequently the difference between
the two sides of the following formula is alternating and factors
through the single bit $\eps^t\mathbf a$, so it vanishes.
\begin{align*}
 S_u(\mathsf{s},\mathsf{s}')={}&\sum_q \mathbf d(u)_q(c_q\wedge\alpha_q)(\mathsf{s},\mathsf{s}')
 +\sum_p h_p\big(z_p\wedge(v_p^t\alpha)\big)(\mathsf{s},\mathsf{s}')\\
 &+\mathbf a^t\Big(\sum_p(\omega_p+h_p)G(v_p)\Big)\mathbf a'.
\end{align*}
On $b\in K$ we have $c_q(b)=b_q$, $z_p(b)=\bar v_p^tb$.
This gives \eqref{kh}. When $u\in J_0$ all $h_p$ and $\mathbf d(u)$ vanish,
giving \eqref{hh}.
\end{proof}

%% file: realization.tex
\section{Prescribing three restrictions}\label{sec:realize}
Proposition~\ref{blocks} determines which arithmetic data can
contribute to a proposed relation. To detect a failure we must make
the corresponding contribution nonzero on actual Selmer classes.
There are two choices to coordinate. The split prime factors of the
twist determine the matrix $R$ and the vectors $v_p$. Once chosen,
they leave us with the isogeny pairing $F$, whose radical controls
which primary classes lift. We will adjust $F$ and one reference
pairing on $K$ by adjoining inert primes without disturbing the
split coordinates. Proposition~\ref{prescribe} combines the choices.

\subsection{Rank of the mixed pairing}

For $u\in J$ write $\Psi_u$ for the form on $K\times H$ in \eqref{kh}.
In any splitting of \eqref{exact} let $C_u$ be the block of $S_u$
on the chosen copy of $H$. If $H_0$ is the right kernel of $\Psi_u$, then
\begin{equation}\label{rank}
 \rk S_u=2\rk \Psi_u+\rk(C_u|_{H_0})\le r+\rk\Psi_u\le 2r.
\end{equation}
Indeed a radical vector projects to $h\in H_0$. Its $K$ coordinate
must represent $C_u(h,-)$ under $K\to H^\vee$, whose image is the
annihilator of $H_0$. This is possible precisely when $h$ belongs
to the radical of the restriction, and the choices differ by the left
kernel of $\Psi_u$. This also proves independence of the restriction from
the splitting.

\subsection{Split primes and the matrix}
Choose positions for split primes $q\equiv1\bmod5$ and specify
$q\equiv1$ or $3\bmod8$ at each position. We can prescribe all bits
$\leg{q}{p}$ for $p\in\cP$ and any matrix $R$ with
$R+R^t=G(\eps)$. Indeed choose primes successively by the Chinese
remainder theorem and Dirichlet's theorem, prescribing the bits at
earlier primes as well. Reciprocity supplies the other half of the
off-diagonal. If their product is $Q_*$, choose one further prime
$l_0\equiv D_* Q_*^{-1}\bmod M$ with
\[
  \leg{l_0}{q}= R_{qq}+\leg{((Q_*/q)(10+2g))}{q}
\]
at each position. These conditions are compatible and $l_0$ is inert
by its residue at 5. This gives $D_0=Q_*l_0$ in the required progression.

\subsection{Inert primes and the two obstructions}
Let $N_*=MD_0$. Let $\widetilde W$ be the space of rational squareclasses
supported on $-1$ and the prime divisors of $N_*$, and put
$W_*=\widetilde W/\langle5\rangle$. View $\cA,K$ inside $W_*$ by their scalar representatives.
We need the following freedom for one reference curve.

\begin{lemma}\label{inert}
If $\cA\cap K=0$ in $W_*$, then $F$ and $F'_1$ can be prescribed
independently as arbitrary alternating forms without changing $R$ or
the vectors $v_p$. Each prescription occurs infinitely often.
\end{lemma}
\begin{proof}
Multiply $D_0$ by distinct new inert primes whose product is
$1\bmod N_*$. At primes of $N_*$ the multiplier is a square locally,
including at 2, and the sign at infinity is unchanged. At every new
prime the scalar images are still the unit lines. The two scalar
spaces therefore stay fixed. On either side, let $\beta,\beta'$ represent
two scalar Selmer classes, chosen as in Section~\ref{sec:descent}
so that they are units at every new prime. The pairing changes by
\begin{equation}\label{variation}
                    \sum_{l\ {\rm new}}\leg{\beta}{l}\leg{\beta'}{l}.
\end{equation}

We compare the two twists for one isogeny at a time.
The middle module for the obstruction is the two-torsion of
the curve on which the composite isogeny is multiplication by two.
A twist acts by a sign, so the middle module and both maps on
two-torsion stay fixed. The kernel and
quotient are trivial lines. A scalar Selmer cocycle lifts globally to
a cocycle in this middle module. Its lifting obstruction lies in
$H^2(\Q,\mu_2)$ and vanishes locally everywhere by the local conditions,
hence vanishes by the Brauer local-global theorem. Use the same lift
before and after multiplication in the cochain formula of
\cite[Definition 3.2 and \S6.1]{MS}. Only differences of local lifts
paired with the second scalar class remain. Away from the fixed and
new places these differences are unramified and give zero.
Fix a new prime $l$. The incoming scalar classes are units there.
If $\beta$ is a square in $\Q_l$ we may take the zero lift on both twists.
Otherwise $\beta$ has the class of 5 since $l$ is inert. On each twist
the rational point of order two projects to this class. Write $T_*$
for this point on the curve under consideration and choose a half $Q_0$ over the algebraic closure. On a tame generator the new
ramified sign replaces the old image of $Q_0$ by its negative.
The difference is $T_*$ since $2Q_0=T_*$ is rational. This works
in both isogeny directions because the two curves have the same
two-division field and the same scalar torsion projection. The difference
of lifts therefore has tame bit $\leg{\beta}{l}$ in the kernel line.
Cupping with the unramified unit $\beta'$ proves \eqref{variation}.
By reciprocity, evaluation at a new prime depends only on its unit
residue modulo $N_*$. This gives a homomorphism from the unit group
to $\widetilde W^\vee$. An inert evaluation takes value one on 5,
so it does not itself descend to $W_*$. By the product condition
the sum of the evaluation
functionals is zero. Thus \eqref{variation} is alternating and kills
5, since each new prime is inert.

To realize a wedge of two functionals on $W_*$, choose unit residues
$h,k'$ modulo $N_*$ giving those functionals and square modulo 5.
This is possible by choosing the bits of $-1,2$ modulo eight and
then the bits of the remaining odd generators by reciprocity.
For one inert residue $g_0$ choose four fresh primes in the classes
\[
        g_0,\quad g_0^{-1}h,\quad g_0^{-1}k',\quad
        g_0 h^{-1}(k')^{-1}.
\]
Their product is 1 modulo $N_*$. Write $a$ for evaluation at $g_0$
and pull the prescribed $f,j$ back to $\widetilde W$. The four
functionals are $a,a+f,a+j,a+f+j$. On $\widetilde W$ we have
\[
 a^{\otimes2}+(a+f)^{\otimes2}+(a+j)^{\otimes2}
 +(a+f+j)^{\otimes2}=f\otimes j+j\otimes f.
\]
The right side descends to $f\wedge j$ on $W_*$ because $f,j$ kill 5.
Wedges span $\Alt(W_*)$. Forms prescribed on disjoint subspaces extend
to this space, so we can impose both desired changes. Further quartets
with zero change give infinitely many twists.
\end{proof}

\subsection{A simultaneous construction}
\begin{prop}\label{prescribe}
Take $0\le r\le n$ with $n-r$ even. On abstract spaces $K,\cA$ of
dimension $n$ fix an $r$-space $H\subseteq\cA$. Prescribe linear maps
\[
 C:U/J\to\Alt(K),\quad \Psi:J/J_0\to\Bil(K,H),\quad
 E_*:J_0/J_1\to\Alt(H).
\]
For infinitely many admissible twists there are identifications with
\eqref{exact} under which $S_u|_K=C(u)$ for all $u$, the mixed block
is $\Psi(u)$ for $u\in J$, and the descended form is $E_*(u)$ for
$u\in J_0$. We use the quotient maps implicitly.
\end{prop}
\begin{proof}
By Lemma~\ref{rows}, extending linear maps from the images of the
three row systems gives
\[
 C|_{U^+}=\sum_p m_p C_p,\qquad \Psi=\sum_p h_p \Psi_p,\qquad
 E_*=\sum_p\omega_p E_p .
\]
For each $p$ combine $C_p,\Psi_p,E_p$ into one alternating form
$T_p$ on $K\oplus\cA$, with these respective blocks on
$K\times K,K\times H,H\times H$. Set the remaining entries to zero
in compatible bases, respecting symmetry.

Start with $2n$ split positions $3\bmod8$ with coordinate vectors
$d_i$. Embed the two bases by starting their columns with
\[
 k_j=d_{2j-1}+d_{2j},\qquad
 \xi_j=d_{2j-1}+\sum_{i<j}k_i,\qquad 1\le j\le n .
\]
These columns are independent. For $G(\eps)$ both spaces are
isotropic and their cross matrix is the identity. Indeed
$\eps^tk_j=0$, $\eps^t\xi_j=1$, $k_i^t\xi_j=\mathbf 1_{i=j}$ and
$\xi_i^t\xi_j=1$ for $i\ne j$.

All further positions are $1\bmod8$ and lie in the radical of
$G(\eps)$. Express each $T_p$ as a sum of wedges. For each $f\wedge j$
use three new positions with rows $f,j,f+j$ on the basis columns.
Write $w_p$ for the indicator of all positions added for $p$.
Prescribe $\bar v_p=w_p$, so $v_p=w_p+\leg{-1}{p}\eps$.
On the extended columns $w_p^t$ vanishes, while $\diag(w_p)$ pulls
back to $T_p$, since
\[
  f\otimes f+j\otimes j+(f+j)\otimes(f+j)=f\wedge j.
\]
Let $Z_*$ have columns the extended $\xi_j$, then the extended $k_j$,
then the new coordinate vectors. Its initial block makes it invertible.
Impose
\[
 Z_*^t R Z_*=\begin{pmatrix}0&I&0\\0&0&0\\0&0&I_{\rm new}\end{pmatrix}.
\]
The required reciprocity condition holds. The right and left kernels
are exactly the prescribed $\cA$ and $K$. Choose the primes as above.
Valuations at the first $2n$ primes show that the two spaces are
disjoint in $W_*$. By Lemma~\ref{inert} choose $F$ with radical $H$
using symplectic blocks on a complement, and set $F'_1=C(e_1)$,
where $e_1$ is the first coordinate vector of $U$.

Now \eqref{kk} gives $C$ on $U^+$ because $G(w_p)$ restricts to
$C_p$ on $K$. The reference value handles the other coset.
In \eqref{kh} the outer products vanish on the left and the diagonal
of $\mathbf d(u)$ supplies $\sum_p h_p(u)\Psi_p$. Finally on $\cA$ the restriction
of $G(v_p)$ equals that of $\diag(w_p)$. Indeed the cross terms with
$w_p$ vanish and the remaining correction is a multiple of $G(\eps)$.
This proves the last assertion by \eqref{hh}.
\end{proof}

\begin{corollary}\label{spectrum}
Fix $u\in U$ and an even $d\ge0$. Among admissible twists of
pure dimension $d$, the possible ranks of $\Phi_D(u)$ are exactly the
even integers from zero to $b$, where
\[
 b=d\quad(u\notin J_0),\qquad
 b=d/2\quad(u\in J_0\setminus J_1),\qquad
 b=0\quad(u\in J_1).
\]
Each occurs for infinitely many such twists.
\end{corollary}
\begin{proof}
Alternation gives even rank. For $u\in J_0$ the form descends to
$H$, of dimension $r\le d/2$, and for $u\in J_1$ it vanishes.
Conversely apply Proposition~\ref{prescribe}, setting unspecified maps
to zero. Rank zero always occurs with $n=d,r=0$. For $u\notin J$
keep these dimensions and choose $C(u)$ of any desired even rank.
For $u\in J\setminus J_0$ and target rank $2m\le d$ take $r=m$,
$n=d-m$ and $\Psi(u)$ of rank $m$. The right kernel is zero, so
\eqref{rank} gives rank $2m$. For $u\in J_0\setminus J_1$ take
$n=r=d/2$ and give $E_*(u)$ any allowed rank. We prescribe a value on a
nonzero class by extending it to a basis. With $n,r$ fixed, these
choices attain $2r$ for $u\in J\setminus J_0$ and
every even rank up to $r$ for $u\in J_0\setminus J_1$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{mainthm} and~\ref{simthm}]
By Corollary~\ref{spectrum}, rank two occurs in dimension two
precisely for $u\notin J_0$. In each even dimension at least four
it occurs precisely for $u\notin J_1$. Together with universal
vanishing on $J_1$ this proves Theorem~\ref{mainthm}.

Under the three dimension inequalities choose the maps in
Proposition~\ref{prescribe} injective. Vanishing then forces membership
successively in $J,J_0,J_1$. Finally, taking $n=d,r=0$ gives $K=V_D$,
so $C$ prescribes the entire family of forms through $U/J$.
\end{proof}

%% file: examples.tex
\section{Examples and finite checks}\label{sec:examples}
\subsection{Why dimension four is needed}
Take $(1,0)$ and $(3,4)$. In the second curve $A=29$, $B=12$ and
\[
 Z=(3+2g)^2,\qquad N=121,\qquad W=-71.
\]
The first has $Z=N=W=1$. At 11 and 71 respectively, $-2a\cdot293$
and $a\cdot293$ for the second curve are nonsquares.
Thus one can take $D_*=293\bmod31240$. The sum of the two basis
vectors belongs to $J_0\setminus J_1$, proving the claims in the
introduction by Theorem~\ref{mainthm}. The two curves cannot become
isogenous over a number field, since the first has good reduction at
71 while the second has negative valuation of its $j$-invariant there.

\paragraph{A numerical check.}
One can see the distinction without choosing bases for the two
Selmer spaces. Take
\[
 D=15\,668\,699\,036\,613=3\cdot7\cdot61\cdot149\cdot82\,091\,377.
\]
The factors are distinct primes and $D\equiv293\bmod31240$.
The split factors are $61,149$, with $R=0$ and $v_{71}=(1,1)^t$.
For the two twists in the order of the introduction, PARI/GP 2.17.2
returns $[0,4,0]$ and $[0,2,2]$ as the first three entries in
\texttt{ellrank} at default effort. The commands are
\begin{verbatim*}
D=15668699036613;
ellrank(ellinit([0,-20*D,0,80*D^2,0]))[1..3]
ellrank(ellinit([0,-45140*D,0,5*484^2*D^2,0]))[1..3]
\end{verbatim*}
We interpret these numbers using the PARI/GP manual
(\texttt{ellrank}, Technical explanation). Denote the second and
third entries by $r_2$ and $s_{\rm GP}$. With the manual's convention,
$d=r_2+s_{\rm GP}$ and $s_{\rm GP}=\dim(G[2]/2G[4])$ for the
Tate--Shafarevich group $G$. Indeed the Kummer sequence maps
two-Selmer onto $G[2]$, and the image from four-Selmer maps onto
$2G[4]$ and contains the rational point classes. Taking the quotient
by the radical therefore gives dimension $s_{\rm GP}$. Thus both pure spaces have dimension four, but
the forms have ranks zero and two. Their sum has rank two under any
identification, as predicted by \eqref{hh} since $H=\cA$ and
$G(v_{71})$ has rank two. This check plays no role in the proof.

\subsection{Equal norms with different prime ideals}
For $(1,2)$ and $(13,2)$ the pairs $(A,B)$ are $(11,2)$ and
$(59,26)$. Both norms are 101, but $A/B$ modulo 101 is respectively
56 and 45. Thus the two factors lie over opposite primes above 101
and $u=(1,1)$ belongs to $J\setminus J_0$.
Take the class of $D=11\cdot113\cdot271$ modulo
$40\cdot19\cdot101\cdot149$. Here $W=-19,149$ respectively,
and substitution gives all four nonsquare bits in \eqref{progression}
equal to one. In the order $11,271$ of the split factors,
\[
 R=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 K=\langle e_2\rangle,\qquad H=\cA=\langle e_1\rangle,\qquad
 v_{101}=\bar v_{101}=(1,1)^t .
\]
Indeed $F$ vanishes on the line $\cA$. Since $h_{101}(u)=1$,
\eqref{kh} gives $S_u(e_2,\mathsf{s})=1$ for any lift
$\mathsf{s}$ of $e_1$. The rational norms alone miss this distinction.

\subsection{Two lists with one relation}
For each of the following lists take the least positive unit residue at
each $p\in\cP$ satisfying \eqref{progression}, together with $13\bmod40$.
The verification below proves compatibility. The prime supports of
$W_iN_i$ are pairwise distinct within each list. At a prime belonging
to just one of two supports, one curve has good reduction and the other
has potentially multiplicative reduction by Section~\ref{sec:descent}.
Potential good reduction is invariant under isogeny, by the good
reduction criterion on a Tate module at an auxiliary prime \cite[Chapter VII, Theorem 7.1]{Sil}. Thus the curves
are pairwise geometrically nonisogenous within each list.

In the table $P_N,P_W$ are the sets of prime divisors of the respective
products. In both lists the row of ones together with the $m_p$ has
rank $\ell-1$. Each of these rows, each oriented row and each row
$\omega_p$ has even weight. By Lemma~\ref{rows} this gives
$J=J_0=J_1=\langle\one\rangle$. The last column gives the smallest
pure dimension in which a single twist realizes this kernel.
Indeed $\binom d2\ge\ell-1$ is necessary, $d$ is even, and
Theorem~\ref{simthm} gives sufficiency with $r=0$.
\[
\begin{array}{rrrrrr}
\toprule
 \ell & |P_N| & |P_W| & |P_N\cap P_W| & \dim J_1 & d_{\min}\\
\midrule
 42 & 48 &28 &7 &1 &10\\
 76 & 87 &44 &0 &1 &14\\
\bottomrule
\end{array}
\]

The entries below are consecutive pairs $x,y$ separated by spaces.
The lists were found by searching for parameters with small prime
divisors of $NW$ and selecting dependencies among the columns.
The verification uses only the displayed integers. We make no claim
of minimality for either list length.

\begingroup\footnotesize
\noindent\textbf{List of length 42}
\begin{verbatim}
   -17     2     -9     2     13     2    213     2      9     4    -23     6     17     6
  -379     8    259     8    197    10     17    12    -39    14     11    14   -227    18
    49    20     99    20    437    26     71    34    181    42   -213    44    139    48
    -1    50    127    56    153    64    833    66    161    72    257    84    227    90
   541   130   -373   158    491   204   1217   204   1347   316   3103   346   1023   394
  1223   492   1121   512    413   586  -3687   712   7063  2050    419  2100   1501  2176
\end{verbatim}
\noindent\textbf{List of length 76}
\begin{verbatim}
     1     0     -1     2     13     2      9     4     -1     6     51     8     41    10
   -11    12    -11    14    133    16     41    18     93    20    277    22    -17    24
    17    24     31    26   -241    28    223    28     71    34    -77    38     77    38
    89    38    -17    46    -31    52   -251    54    349    54    271    58    -11    62
   173    88    227    90    143    96   2983   108    497   118    -37   128     21   128
  -391   130    143   142    333   160  12521   186   1529   212     39   232   -509   248
  1461   254    319   370  -1961   410    709   430    703   436   4773   446    349   468
  1617   500    597   554   -693   586   4133   588   1219   652    347   670   1661   774
   397   840  -1879   854   1087   870    743   992   2727  1364   7887  1396   1211  1402
  1797  1892   9737  2078  -5759  2502   1791  2530   7457  3406  15031  3424   4141  3462
  2779  3898    769  4516   2879  4744  10659 12014   4467 12160 -12379 13046
\end{verbatim}
\endgroup

\clearpage
\subsection{Verification}
The following Python 3.10 code takes either block as a string.
It factors by trial division, retaining even valuations for the local
tests. The keys of the two sets of rows are $p$ and $(p,A/B\bmod p)$.
The binary elimination needs only the unoriented rows and the row
of ones, since the other rows all annihilate the vector of ones.
To reproduce the calculation from the paper
alone, for each block save the code as \texttt{verify.py}, put the block in
\texttt{pairs.txt} and append
\texttt{print(check(open("pairs.txt").read()))} to the code.
Run \texttt{python3 verify.py} with assertions enabled. The return values are the first four
entries of the corresponding row of the table.
\begingroup\small
\begin{verbatim}
from math import gcd

def check(block):
    z = list(map(int, block.split()))
    n = len(z)//2
    assert len(z) == 2*n and n in (42, 76)
    N, O, W, signs, seen = {}, {}, {}, {}, set()
    for i, (x, y) in enumerate(zip(z[::2], z[1::2])):
        assert gcd(x, y) == gcd(x, 10) == 1 and y%2 == 0
        A, B = x*x-5*x*y+5*y*y, x*y
        a = 10*(A*A+2*A*B+5*B*B)
        support = set()
        for t, rows, unit in [(abs(A*A-5*B*B), N, -2*a),
                               (abs(x*x-5*y*y), W, a)]:
            assert t > 0
            p = 2
            while t > 1:
                if t%p:
                    p += 1
                    continue
                assert p > 5 and unit%p
                bit = pow(unit, (p-1)//2, p)
                assert signs.setdefault(p, bit) == bit
                support.add(p)
                while t%p == 0:
                    t //= p
                    rows[p] = rows.get(p, 0) ^ (1 << i)
                    if rows is N:
                        key = (p, A*pow(B, -1, p)%p)
                        O[key] = O.get(key, 0) ^ (1 << i)
        fs = frozenset(support)
        assert fs not in seen
        seen.add(fs)
    for rows in (N, O, W):
        assert all(v.bit_count()%2 == 0 for v in rows.values())
    piv = {}
    for v in [(1 << n)-1, *N.values()]:
        while v:
            j = v.bit_length()
            if j not in piv:
                piv[j] = v
                break
            v ^= piv[j]
    assert len(piv) == n-1
    return n, len(N), len(W), len(N.keys() & W.keys())
\end{verbatim}
\endgroup